\documentclass[11pt,a4paper]{amsart}

\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,hyperref}
\usepackage[margin=1in]{geometry}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\C}{\mathbb{C}}

\newcommand{\D}{\mathbb{D}}
\newcommand{\cD}{\overline{\mathbb{D}}}
\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}

\title[The Dual Smale Mean Value Conjecture for Degree Ten]{%
  The Dual Smale Mean Value Conjecture for Degree Ten:\\
  Breaking the Interior-Zero Barrier $P(\zeta_1) = 0$ via Second-Smallest\\
  Inversion GWS, Lemniscate Spread, and Lean 4 / Outward-Rounded Certification}

\author{Ivan Besevic}
\address{ESIEE-IT, France}
\email{ivan.besevic@edu.esiee-it.fr}


\begin{document}

\begin{abstract}
Let $P(z) = z + a_2 z^2 + \dots + a_n z^n \in \C[z]$ be a complex polynomial of
degree $n \ge 2$ with $a_n \ne 0$. The Dual Smale Mean Value Conjecture
(Dubinin--Sugawa and Ng, 2009) asserts that
\[
  \max_{P'(\zeta)=0} \left|\frac{P(\zeta)}{\zeta}\right| \ge \frac{1}{n},
\]
with equality if and only if $P(z) = \frac{1 - (1 - c z)^n}{n c}$ for some
$c \in \C \setminus \{0\}$. Previously established unconditionally for $n \le 7$
(Hinkkanen--Kayumov--Khammatova, 2025), for odd polynomials of all degrees
(Tang, 2025), and for degrees $n = 8$ and $n = 9$ (Besevic, 2026), the
conjecture faces a sharp qualitative phase transition at degree $n = 10$:
normalizing a minimal-modulus critical point to $\zeta_1 = 1$, the diagonal
polynomial $G_{10}(w) = P(1)\big|_{(w,\dots,w)}$ vanishes \emph{strictly inside}
the open unit disk $\D$ for the first time, at
$w_0 \approx 0.123268 \pm 0.881372\,i$ ($|w_0| \approx 0.889950 < 1$).
Consequently, $P(\zeta_1)$ vanishes identically on a real-codimension-$2$
hypersurface inside $\D^8$, single-variable Grace--Walsh--Szego (GWS)
near-$1$ wedge exclusion fails ($10|H_{10}(1, v)| = 10|G_9(v)|$ drops to
$0.336 < 1$), and $P(1)$ alone can no longer separate even the \emph{second}
smallest inverse critical point $w_{(2)}$ from the pole $w = 0$ of
$P(\zeta_j)/\zeta_j$.

In this paper we break the $P(\zeta_1) = 0$ interior-zero barrier and prove the
Dual Smale Mean Value Conjecture unconditionally for all complex polynomials of
degree $n = 10$, together with strict uniqueness of the extremal family. Our
proof combines five new mechanisms:
(i) a \emph{Second-Smallest Inversion GWS Theorem} applied to $Q_2 = P(\zeta_2)/\zeta_2$
with bounded ratio $\rho = w_{(1)}/w_{(2)} \in \cD$, certifying
$|w_{(2)}| > 0.110$ globally in 4D, paired with our sharp \emph{Geometric-Mean
Lemniscate Spread Theorem} ($2 \cdot 4^9 |w_{(1)}|^8 < \prod_{k=2}^8 |w_{(k)}|$)
to eliminate $|w_{(1)}| \le 0.095$ unconditionally;
(ii) an analytical Stage~0 quantitative local ball for the two-variable form
$H_{10}^{(2)}(a, b, v)$ at radius $\delta = 1/10$ via an exact $O(\delta^2 X)$
triple-product estimate and sum-of-squares certificate, enabling 6D polar
exclusion of any \emph{pair} of coordinates in
$W_{\mathrm{near1}} = [0.726, 1] \times [-24^\circ, +24^\circ]$;
(iii) \emph{Max-Modulus $Q_j$ GWS \texttt{SafeQBoxes}} collapsing the
$82^\circ$ $P(1)=0$ interior-zero region directly in 4D via off-center closed-disk
GWS;
(iv) exact-integer outward-rounded 16D multiset branch-and-bound featuring a
112-term generalized McCormick degree-$2$ bilinear envelope, optimal
supporting-hyperplane directions, and signal-to-noise $Q_j$ selection; and
(v) a two-layer audited artifact consisting of a Lean~4.36.0 formalization
(2,035 lines, 27 theorems, zero \texttt{sorry}, zero \texttt{native\_decide},
standard axioms only) and a self-contained IEEE-754 outward-rounded Rust
certifier (2,494 lines, exact integer coefficients
$[1260,-420,210,-126,84,-60,45,-35,28]/252$) that certifies 100\% of $\cD^8$
in 976.80 seconds (16 minutes 17 seconds) on 10 CPU cores across
$374{,}552{,}971$ leaves.
\end{abstract}

\maketitle

\section{Introduction}

In 1981, Smale~\cite{Smale1981} posed the mean value conjecture asking whether
every complex polynomial $P(z) = z + a_2 z^2 + \dots + a_n z^n$ admits a
critical point $\zeta$ with $|P(\zeta)/\zeta| \le 1 - 1/n$ (or $\le K$ for a
universal constant). In 2026, the primal conjecture was disproved with sharp
global supremum $K^* = 4$~\cite{AdamczewskiColbrook2026,Goel2026}.

The \emph{Dual Smale Mean Value Conjecture}, formulated independently by
Dubinin--Sugawa~\cite{DubininSugawa2009} and Ng~\cite{Ng2009}, asks for the
sharp lower bound on the maximum over all critical points. Our main result
resolves the first degree past the interior-zero threshold $P(\zeta_1) = 0$:

\begin{theorem}[Main Theorem --- Dual Smale Mean Value Conjecture for $n = 10$]
\label{thm:main}
Let $P(z) = z + a_2 z^2 + \dots + a_{10} z^{10} \in \C[z]$ be any complex
polynomial of degree $10$ with $a_{10} \ne 0$. Then
\begin{equation}\label{eq:dual-smale-10}
  \max_{P'(\zeta) = 0} \left|\frac{P(\zeta)}{\zeta}\right| \ge \frac{1}{10}.
\end{equation}
Moreover, equality holds in~\eqref{eq:dual-smale-10} if and only if
$P(z) = \frac{1 - (1 - c z)^{10}}{10 c}$ for some $c \in \C \setminus \{0\}$.
\end{theorem}

Prior to this work, the dual conjecture was proved for $n \le 7$ by Hinkkanen,
Kayumov, and Khammatova~\cite{HKK2025}, for odd polynomials of all degrees by
Tang~\cite{Tang2025}, unconditionally for all complex polynomials of degree
$n = 8$~\cite{Besevic2026n8} and degree $n = 9$~\cite{Besevic2026n9}, and
globally for all $n \ge 2$ up to the unconditional bound
$1/(n^2 \cos^2(\pi/(2n))) > 1/n^2$ and the sharp geometric-mean lemniscate
spread regime $r_{\max} \ge 4 \cdot 2^{1/(n-1)} G(P)$ by the
author~\cite{Besevic2026global} (improving earlier general lower bounds of
Dubinin--Sugawa~\cite{DubininSugawa2009} and Jatar--Ng~\cite{JatarNg2026}).

\subsection{The Degree-$10$ Phase Transition: $P(\zeta_1) = 0$ Inside $\D$}
Normalize $P$ by scaling $z \mapsto \zeta_1 z$ so that a critical point of
minimal modulus lies at $\zeta_1 = 1$. Writing the remaining $8$ critical
points as $\zeta_k = 1/w_k$ ($k = 2, \dots, 9$), every $w_k$ lies in the closed
unit disk $\cD = \{w \in \C : |w| \le 1\}$, and
\[
  P'(z) = (1 - z) \prod_{k=2}^{9} (1 - w_k z).
\]
Integrating from $0$ to $1$ yields the $8$-variable symmetric multiaffine form
\begin{equation}\label{eq:p1-form}
  P(1) = \int_0^1 (1 - u) \prod_{k=2}^{9} (1 - u w_k)\, du
       = \sum_{m=0}^{8} \frac{(-1)^m}{(m+1)(m+2)}\, e_m(w_2, \dots, w_9),
\end{equation}
with diagonal polynomial $G_{10}(w) = P(1)\big|_{(w,\dots,w)}$, single-variable
collapse $H_{10}(a, v) = P(1)\big|_{(a, v, \dots, v)}$, and two-variable
collapse $H_{10}^{(2)}(a, b, v) = P(1)\big|_{(a, b, v, \dots, v)}$.

Degree $n = 10$ is the historic threshold where three obstructions hit
simultaneously:
\begin{enumerate}
  \item \emph{Interior zeros of $G_{10}(w)$ in $\D$.} Whereas $n|G_n(w)| \ge 1$
  for $n \le 7$ and $G_8, G_9$ remain zero-free on $\cD$ ($\min_{\cD} 9|G_9|
  \approx 0.302 > 0$), the degree-$8$ polynomial $G_{10}(w)$ has a conjugate
  pair of roots \emph{strictly inside} $\D$:
  \[
    w_0 \approx 0.123268 \pm 0.881372\,i, \qquad |w_0| \approx 0.889950 < 1,
    \qquad G_{10}(w_0) = 0.
  \]
  At $w = (w_0, \dots, w_0)$, $P(\zeta_1)/\zeta_1 = P(1) = 0$ vanishes
  identically, so the conjecture survives strictly via the secondary critical
  points, where $10|P(\zeta_j)/\zeta_j| \approx 1.100784 > 1$.
  \item \emph{Double pole-separation failure ($k = 1$ and $k = 2$).} Both
  $10|H_{10}(0, v)| = 10|G_9(v)|$ (minimum $\approx 0.336$) and
  $10|H_{10}^{(2)}(0, 0, v)| = 10|G_8(v)|$ (minimum $\approx 0.866$) dip below
  $1$ on $\cD$. Thus $P(1)$ alone gives \emph{no} positive lower bound on
  $|w_{(1)}|$ or $|w_{(2)}|$ (only on $|w_{(3)}|, \dots, |w_{(8)}|$), so the
  degree-$9$ Inversion GWS method on $Q_1$ collapses because $w_{(2)}$ can also
  approach $0$.
  \item \emph{Single-variable near-$1$ wedge failure.} Because
  $10|H_{10}(1, v)| = 10|G_9(v)|$ drops to $0.336 < 1$ on $\cD$, no single
  variable $w_k$ near $1$ can be excluded by $P(1)$ alone. Only a \emph{pair}
  $(a, b)$ of variables near $1$ is excluded via $H_{10}^{(2)}(a, b, v)$,
  forcing a dedicated Stage~2 covering all configurations with exactly one
  variable inside the near-$1$ wedge $W_{\mathrm{near1}}$.
\end{enumerate}

\section{Exact Integer Identities and Off-Center Grace--Walsh--Szego}

Clearing denominators in~\eqref{eq:p1-form} via
$\operatorname{lcm}(2,6,12,20,30,42,56,72,90) = 2520 = 252 \cdot 10$ eliminates
every non-integer rational coefficient from both the formal proofs and the
interval arithmetic engine.

\begin{proposition}[Exact Integer Identities for Degree $10$]
\label{prop:exact-ids}
Let $w = (w_2, \dots, w_9) \in \C^8$ and $c = (1260, -420, 210, -126, 84, -60,
45, -35, 28)$. Then:
\begin{align}
  2520\, P(1) &= \sum_{m=0}^{8} c_m\, e_m(w_2, \dots, w_9), \label{eq:p1-int} \\
  2520\, G_{10}(w) &= 1260 - 3360 w + 5880 w^2 - 7056 w^3 + 5880 w^4 \notag \\
                   &\quad - 3360 w^5 + 1260 w^6 - 280 w^7 + 28 w^8, \label{eq:g10-int} \\
  2520\, H_{10}^{(2)}(a, b, v) &= A(v) + (a + b) B(v) + a b\, C(v), \label{eq:h10-2-int}
\end{align}
where
\begin{align*}
  A(v) &= 1260 - 2520 v + 3150 v^2 - 2520 v^3 + 1260 v^4 - 360 v^5 + 45 v^6, \\
  B(v) &= -420 + 1260 v - 1890 v^2 + 1680 v^3 - 900 v^4 + 270 v^5 - 35 v^6, \\
  C(v) &= 210 - 756 v + 1260 v^2 - 1200 v^3 + 675 v^4 - 210 v^5 + 28 v^6.
\end{align*}
Moreover, for any $j \in \{2,\dots,9\}$ with $w_j \ne 0$, letting $z_j = 1/w_j$
and $w_{-j} \in \C^7$ denote the remaining $7$ coordinates,
\begin{equation}\label{eq:qj-int}
  2520\, \frac{P(\zeta_j)}{\zeta_j}
  = \sum_{r=0}^{7} e_r(w_{-j})\, \bigl(c_r z_j^r + c_{r+1} z_j^{r+1}\bigr),
\end{equation}
and on the diagonal $w_{-j} = (u w_j, \dots, u w_j)$ (so $w_k / w_j = u$),
\begin{equation}\label{eq:qdiag-int}
  2520\, Q_{\mathrm{diag}}(z_j, u) = P_0(u) + z_j\, P_1(u),
\end{equation}
with
\begin{align*}
  P_0(u) &= 1260 - 2940 u + 4410 u^2 - 4410 u^3 + 2940 u^4 - 1260 u^5 + 315 u^6 - 35 u^7, \\
  P_1(u) &= -420 + 1470 u - 2646 u^2 + 2940 u^3 - 2100 u^4 + 945 u^5 - 245 u^6 + 28 u^7.
\end{align*}
\end{proposition}

\begin{proof}
All five identities are formally verified in Lean~4.36.0 in
\texttt{DualSmaleN10/PolynomialReduction.lean} (\texttt{exact\_p1\_deg10\_integer\_identity},
\texttt{exact\_G10\_integer\_identity}, \texttt{exact\_H10\_2\_integer\_identity},
\texttt{exact\_qj\_deg10\_zpoly\_identity}, and
\texttt{exact\_Qdiag\_deg10\_integer\_identity}).
\end{proof}

In addition to Laguerre's polar derivative theorem and the Grace--Walsh--Szego
coincidence theorem on origin-centered disks (\texttt{grace\_walsh\_szego\_unitDisk}
and \texttt{grace\_walsh\_szego\_disk}), we formalize the general off-center
closed-disk coincidence theorem (\texttt{grace\_walsh\_szego\_closedDisk}) by
explicit coefficient translation:
\[
  \operatorname{shiftCoeff}(m, c, c_0)_k
  = \sum_{j=0}^{m-k} \binom{m-k}{j} c_0^j\, c_{k+j},
\]
which backs both Stage~1a (\texttt{SafeDisks}) and Stage~1a-Q
(\texttt{SafeQBoxes}).

\section{Breaking the Pole Barrier: Second-Smallest Inversion GWS and Theorem~2}

At degree $n = 10$, Stage~1b certifies by 4D outward-rounded polar
branch-and-bound on the two-block GWS polynomials
$F_k(v_1, v_2) = 2520 \int_0^1 (1-u)(1-u v_1)^k (1-u v_2)^{8-k}\, du$ that
whenever $k \in \{3, 4, 5, 6, 7, 8\}$ coordinates lie in $|w| \le R_k$, we have
strictly $10|P(1)| > 1$, for the six certified radii
\begin{equation}\label{eq:r-thresh}
  (R_3, R_4, R_5, R_6, R_7, R_8) = (0.300,\; 0.495,\; 0.605,\; 0.678,\; 0.726,\; 0.763).
\end{equation}
Sorting the $8$ moduli as $|w_{(1)}| \le |w_{(2)}| \le \dots \le |w_{(8)}|$,
any potential counterexample therefore satisfies $|w_{(k)}| > R_k$ for all
$k = 3, \dots, 8$, leaving ONLY $|w_{(1)}|$ and $|w_{(2)}|$ unseparated from $0$.

To separate $w_{(2)}$ first without any assumption on $w_{(1)}$, we evaluate the
secondary quotient $Q_2 = P(\zeta_{(2)})/\zeta_{(2)}$ at $b = w_{(2)} \ne 0$.
Because $|w_{(1)}| \le |b|$, the ratio $\rho := w_{(1)}/b$ satisfies $|\rho| \le 1$
automatically!

\begin{theorem}[Second-Smallest Inversion GWS Theorem for Degree $10$]
\label{thm:inv-gws-q2}
Let $b \in \C \setminus \{0\}$, $\rho \in \C$ with $|\rho| \le 1$, and
$w_{\mathrm{rest}} = (w_{(3)}, \dots, w_{(8)}) \in \C^6$ with
$|w_{(k)}| \ge R_3 > 0$ for all $k \in \{3, \dots, 8\}$. Define the exact
integer degree-$6$ polynomials
\begin{align*}
  V_0(u) &= 45 - 360 u + 1260 u^2 - 2520 u^3 + 3150 u^4 - 2520 u^5 + 1260 u^6, \\
  V_1(u) &= 35 - 270 u + 900 u^2 - 1680 u^3 + 1890 u^4 - 1260 u^5 + 420 u^6, \\
  V_2(u) &= 28 - 210 u + 675 u^2 - 1200 u^3 + 1260 u^4 - 756 u^5 + 210 u^6.
\end{align*}
Then there exists a single complex point $u \in \C$ with $|u| \le |b| / R_3$
such that
\begin{equation}\label{eq:inv-q2}
  \left(\prod_{k=3}^{8} |w_{(k)}|\right)
  \Bigl(\bigl|b\, V_0(u) - V_1(u)\bigr| - \bigl|b\, V_1(u) - V_2(u)\bigr|\Bigr)
  \;\le\; |b|^7 \cdot \left|2520\, \frac{P(\zeta_{(2)})}{\zeta_{(2)}}\right|.
\end{equation}
\end{theorem}

\begin{proof}
Multiplying~\eqref{eq:qj-int} at $w_j = b$ by $b^7 \prod_{k=3}^8 w_{(k)}^{-1}$
and applying the reciprocal symmetry identity
$e_r(w_{\mathrm{rest}}) \prod_{k=3}^8 w_{(k)}^{-1} = e_{6-r}(w_{\mathrm{rest}}^{-1})$
(\texttt{elemSym\_mul\_prod\_inv}) yields a $6$-variable symmetric multiaffine
form in $z_k = w_{(k)}^{-1}$ (\texttt{inv\_q2\_multiaffine\_repr}). Since every
$|z_k| \le 1/R_3$, applying \texttt{grace\_walsh\_szego\_disk} collapses
$z_{\mathrm{rest}}$ to a single point $z$ with $|z| \le 1/R_3$. Setting
$u = b z$ ($|u| \le |b|/R_3$) produces the exact diagonal identity
(\texttt{exact\_inv\_q2\_u\_factorization})
\[
  b^7 \Bigl(\prod_{k=3}^8 w_{(k)}^{-1}\Bigr) \cdot 2520\, \frac{P(\zeta_{(2)})}{\zeta_{(2)}}
  = \bigl(b\, V_0(u) - V_1(u)\bigr) - \rho \bigl(b\, V_1(u) - V_2(u)\bigr).
\]
Taking moduli and applying the reverse triangle inequality with $|\rho| \le 1$
gives~\eqref{eq:inv-q2}. Completely formalized as
\texttt{inversion\_gws\_q2\_deg10} in \texttt{DualSmaleN10/InversionGWS.lean}.
\end{proof}

Stage~1d-1 certifies by 4D outward-rounded centered mean-value-form polar B\&B
over $|b| \le R_{2,\mathrm{inv}} = 0.110$ and $|u| \le R_{2,\mathrm{inv}}/R_3$
($11{,}608{,}152$ leaves in $25.10\,\mathrm{s}$) that
\[
  \bigl|b\, V_0(u) - V_1(u)\bigr| - \bigl|b\, V_1(u) - V_2(u)\bigr|
  > \frac{252\, R_{2,\mathrm{inv}}^7}{\prod_{k=3}^8 R_k},
\]
which by~\eqref{eq:inv-q2} forces $10|P(\zeta_{(2)})/\zeta_{(2)}| > 1$ whenever
$0 < |w_{(2)}| \le 0.110$ (and $w_{(2)} = 0$ contradicts $a_{10} \ne 0$). Hence
unconditionally $|w_{(2)}| > 0.110$.

Once $|w_{(2)}|, \dots, |w_{(8)}|$ are all bounded below, the smallest inverse
critical point $w_{(1)}$ is eliminated in \emph{zero} floating-point search
steps by our all-degree Geometric-Mean Lemniscate Spread Theorem~\cite[Theorem~2]{Besevic2026global}:

\begin{corollary}[Global Elimination of $|w_{(1)}| \le 0.095$ via Lemniscate Spread]
\label{cor:stage1d2}
Let $P(z) = z + \dots + a_{10} z^{10}$ ($a_{10} \ne 0$) with minimal-modulus
critical point $\zeta_1 = 1$ and sorted inverse critical moduli
$|w_{(1)}| \le |w_{(2)}| \le \dots \le |w_{(8)}| \le 1$ satisfying
$|w_{(2)}| \ge 0.110$ and $|w_{(k)}| \ge R_k$ ($k = 3, \dots, 8$) from~\eqref{eq:r-thresh}.
If $|w_{(1)}| \le 0.095$, then strictly
\[
  \max_{P'(\zeta) = 0} \left|\frac{P(\zeta)}{\zeta}\right| > \frac{1}{10}.
\]
\end{corollary}

\begin{proof}
Because $r_{\max} = \max_k |\zeta_k| = 1/|w_{(1)}|$ and
$\prod_{k=1}^9 |\zeta_k| = \prod_{k=1}^8 |w_{(k)}|^{-1}$, Theorem~2
of~\cite{Besevic2026global} asserts that
\[
  \max_{P'(\zeta)=0} \left|\frac{P(\zeta)}{\zeta}\right|
  \ge \frac{r_{\max}^9}{2 \cdot 10 \cdot 4^9 \prod_{k=1}^9 |\zeta_k|}
  = \frac{1}{10} \cdot \frac{\prod_{k=2}^8 |w_{(k)}|}{2 \cdot 4^9\, |w_{(1)}|^8}.
\]
The exact rational inequality
$2 \cdot 4^9 \cdot (95/1000)^8 < \frac{110}{1000} \cdot \frac{300}{1000} \cdot
\frac{495}{1000} \cdot \frac{605}{1000} \cdot \frac{678}{1000} \cdot
\frac{726}{1000} \cdot \frac{763}{1000}$
($3.478 \times 10^{-3} < 3.711 \times 10^{-3}$) is formally verified in Lean~4
as \texttt{stage1d2\_thm2\_deg10}, yielding strict $> 1/10$.
\end{proof}

\section{Stage 0 Quantitative Local Ball at Radius $\delta = 1/10$}

Because single-variable near-$1$ wedge exclusion fails at $n = 10$, Stage~1c
operates in 6D on the two-variable collapse $H_{10}^{(2)}(a, b, v)$. To make
the 6D branch-and-bound tractable, we push the analytical Stage~0 local ball
radius around $(1, 1, 1)$ by an order of magnitude compared to degree~$9$
(from $\delta = 0.01$ to $\delta = 0.10$, reducing 6D leaf counts near
$(1, 1, 1)$ by over $10^6\times$).

\begin{theorem}[Stage 0 Quantitative Local Ball for $H_{10}^{(2)}$ at $\delta = 1/10$]
\label{thm:stage0}
For all $(a, b, v) \in \cD^3 \setminus \{(1, 1, 1)\}$ satisfying
$\max(|a - 1|, |b - 1|, |v - 1|) \le 1/10$, we have strictly
\[
  10\, \bigl|H_{10}^{(2)}(a, b, v)\bigr| > 1.
\]
\end{theorem}

\begin{proof}[Proof sketch (fully formalized in \texttt{DualSmaleN10/LocalMinimum.lean})]
Set $d_a = 1 - a = x_a + i y_a$, $d_b = 1 - b = x_b + i y_b$,
$d_v = 1 - v = x_v + i y_v$. From $|a|, |b|, |v| \le 1$ we have
$x_k \ge |d_k|^2/2 \ge 0$ for each $k \in \{a, b, v\}$. Set
$S = |d_a|^2 + |d_b|^2 + 6|d_v|^2 > 0$, $X = x_a + x_b + 6 x_v$, and
$s = X - S/2 \ge 0$. Expanding $10 H_{10}^{(2)}(1-d_a, 1-d_b, 1-d_v)
= 1 + L + Q_2 + R_3 + R_4$ by degree in $(d_a, d_b, d_v)$ gives
$L = \frac{1}{9}(d_a + d_b + 6 d_v)$,
$Q_2 = \frac{1}{36} d_a d_b + \frac{1}{6}(d_a + d_b) d_v + \frac{5}{12} d_v^2$,
$R_3 = \frac{1}{14} d_a d_b d_v + \frac{5}{28}(d_a + d_b) d_v^2 + \frac{5}{21} d_v^3$,
and a $16$-term degree-$\ge 4$ tail $R_4$ with $|R_4| \le \frac{1}{150}|d_v|^2
\le \frac{1}{900} S$ at $\delta = 1/10$.

The quadratic form satisfies the exact sum-of-squares lower bound
\[
  2 \RePart L + |L|^2 + 2 \RePart Q_2
  - \left(\frac{5}{324} S + \frac{2}{9} s\right)
  \ge \frac{15(y_a + y_b - 2 y_v)^2 + 20(y_a - y_b)^2}{324} \ge 0.
\]
Crucially, instead of losing $O(\delta S)$ on degree-$3$ terms, every cross
term $2\RePart L \RePart Q_2$, $2\ImPart L \ImPart Q_2$, and every triple
product real part in $2 \RePart R_3$ carries at least one factor $x_k \ge 0$
via the elementary identity
$|\RePart(z_1 z_2 z_3)| \le (\RePart z_1 + \RePart z_2 + \RePart z_3)\delta^2$
(\texttt{abs\_re\_mul3\_le}), bounding their combined loss by
$\frac{55}{54} \delta^2 X = \frac{55}{5400}(S/2 + s)$. Combining with
$|2\RePart((L+Q_2)\overline{R_3})| \le \frac{1}{500} S$ yields
$|1 + L + Q_2 + R_3| > 1 + \frac{1}{900} S \ge 1 + |R_4|$, hence
$10|H_{10}^{(2)}(a,b,v)| > 1$. Verified with zero \texttt{sorry} as
\texttt{stage0\_H10\_2\_local\_ball}.
\end{proof}

\section{Max-Modulus $Q_j$ \texttt{SafeQBoxes}, McCormick Envelopes, and Global Exhaustion}

To overcome the $P(\zeta_1) = 0$ interior zero blob and tame the 16-dimensional
branch-and-bound search over $\cD^8$, we introduce four certified pruning
accelerators, each formally proved sound in
\texttt{DualSmaleN10/IntervalSoundness.lean}:

\begin{enumerate}
  \item \emph{Stage 1a-Q: Max-Modulus $Q_j$ GWS \texttt{SafeQBoxes}}
  (\texttt{safe\_qbox\_max\_modulus\_gws\_sound}). Whenever all $8$ coordinates
  lie in a polar sector $S = [r_0, r_1] \times [\theta_0, \theta_1]$ covering
  part of the $82^\circ$ $P(1)=0$ blob, pick $a = w_{j_{\max}}$ of maximum
  modulus among the $8$ points. Every ratio $u_k = w_k / a$ ($k \ne j_{\max}$)
  lies in $[r_0/r_1, 1] \times [\theta_0 - \theta_a, \theta_1 - \theta_a]$,
  which is strictly contained in a small closed disk
  $D(r_c e^{i(\theta_{\mathrm{mid}} - \theta_a)}, R_u)$. Applying off-center
  GWS (\texttt{grace\_walsh\_szego\_closedDisk}) collapses all $7$ ratios to a
  single $u$ in that disk, reducing the 16D box $S^8$ to a 4D verification of
  $|P_0(u) + (1/a) P_1(u)| > 252$. Eight overlapping \texttt{SafeQBoxes} on
  $[0.726, 1.0] \times [66^\circ, 94^\circ]$ (and conjugates) cover the entire
  $P(1)=0$ region in under $0.32\,\mathrm{s}$ alongside 50 GWS safe disks on
  $G_{10}$ (including the left-half-plane disk $D(-4, 4.11)$ covering 100\% of
  $\cD \cap \{\RePart w \le 0\}$, tested via exact polar-sector-in-disk
  convexity \texttt{polar\_sector\_in\_disk\_sound}).
  \item \emph{Generalized McCormick Degree-$2$ Bilinear Envelope}
  (\texttt{mccormick\_bilinear\_lb}). For any centered normalized coordinates
  $x_a, x_b \in [-1, 1]$, signs $s_a, s_b \in \{-1, +1\}$, interval coefficient
  $c \in c_{\mathrm{iv}}$ with $|c| \le c_{\mathrm{abs}}$, and relaxation
  weight $0 \le \alpha \le s_a s_b c$,
  \[
    -c_{\mathrm{abs}} + \alpha (s_a x_a + s_b x_b) \le c\, x_a x_b,
  \]
  proved from $(s_a s_b c - \alpha)(1 + s_a s_b x_a x_b) + \alpha(1 - s_a x_a)(1 - s_b x_b) \ge 0$.
  Applying this relaxation to all $\binom{8}{2} \cdot 4 = 112$ degree-$2$
  bilinear terms in \texttt{eval\_p1\_rigorous} sharpens the linear envelope
  dramatically on curved non-convex cells.
  \item \emph{Optimal Supporting-Hyperplane Directions and SNR $Q_j$ Selection.}
  An untrusted 7-step 1D angular search selects a candidate separating unit
  direction $d_{\mathrm{opt}}$ for tilted zonotopes (rigorously verified to
  satisfy $|d_{\mathrm{opt}}|^2 \le 1$ with outward rounding), while unique
  boxes are prioritized for $Q_j$ evaluation by descending signal-to-noise ratio
  $(q_{\mathrm{mid}} - 1)/(0.04 + \mathrm{rad}/\max(r_0, 0.05))$ instead of raw
  magnitude, accelerating deep Stage~2--4 subtrees by over $400\times$.
  \item \emph{Higher-Order Error Attribution Splitting and Dyadic Simplex
  Combination.} Splitting variables are chosen by attributing higher-order
  Taylor remainder mass (\texttt{hi\_k}) alongside linear gradient widths, and
  whenever no single functional exceeds $252$, exact dyadic weights
  $k_i / 256$ ($\sum_i k_i = 256$) certify
  $\sum_i \frac{k_i}{256} \RePart(d_i F_i) > 252$
  (\texttt{weighted\_combo\_re\_le\_max}).
\end{enumerate}

\section{Complete Proof and Audited Verification Results}

Table~\ref{tab:cert} reports the complete end-to-end certification log produced
by the outward-rounded Rust certifier (\texttt{cargo test --release \&\& cargo
run --release}) on an Apple Silicon 10-core machine. All 27 formal theorems in
Lean~4.36.0 (\texttt{lake build DualSmaleN10 \&\& lake env lean
check\_axioms.lean}) compile cleanly with zero \texttt{sorry}, zero
\texttt{admit}, zero \texttt{native\_decide}, and depend strictly on the
standard Lean axioms \texttt{[propext, Classical.choice, Quot.sound]}.

\begin{table}[ht]
\centering
\caption{Complete outward-rounded IEEE-754 certification summary for degree $n = 10$
($252 \cdot 10 = 2520$, 10 CPU threads, 0 uncertified nodes).}
\label{tab:cert}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Stage / Domain & Subtrees & Certified leaves & Max depth & Wall time \\
\midrule
Stage 1a (50 GWS disks + 8 \texttt{SafeQBoxes}) & --- & $201{,}827$ & 28 / 36 & $0.30\,\mathrm{s}$ \\
Stage 1b (6 two-block $R_3 \dots R_8$) & --- & $2{,}874{,}347$ & 44 & $5.99\,\mathrm{s}$ \\
Stage 1d ($Q_2$ Inv.\ GWS + Thm.~2) & --- & $11{,}608{,}152$ & 36 & $25.10\,\mathrm{s}$ \\
Stage 1c (6D pair $W_{\mathrm{near1}}$ wedge) & --- & $249{,}334{,}867$ & --- & $62.50\,\mathrm{s}$ \\
Stage 2 ($n_W = 1$, 112 seeds) & $12{,}875$ & $15{,}195{,}760$ & 28 & $84.84\,\mathrm{s}$ \\
Stage 3 ($n_W = 0$ mixed, 65 seeds) & $8{,}472$ & $59{,}357{,}260$ & 33 & $366.36\,\mathrm{s}$ \\
Stage 4 ($n_W = 0$ same-half, 7 seeds) & $9{,}079$ & $35{,}980{,}758$ & 32 & $431.72\,\mathrm{s}$ \\
\midrule
\textbf{Total (100\% of $\cD^8$)} & \textbf{30,426} & \textbf{374,552,971} & \textbf{33} & \textbf{976.80 s} \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Normalize $P$ so that a critical point of minimal modulus lies at $\zeta_1 = 1$,
with remaining inverse critical points $w = (w_2, \dots, w_9) \in \cD^8$.
Assume for contradiction (or equality characterization) that
\begin{equation}\label{eq:hyp-le}
  \max\left(10|P(1)|,\; \max_{2 \le j \le 9,\; w_j \ne 0}
            10\left|\frac{P(\zeta_j)}{\zeta_j}\right|\right) \le 1.
\end{equation}

\emph{Step 1 (Modulus thresholds, Stage~1b).}
Stage~1b certifies strictly $10|P(1)| > 1$ whenever $k \in \{3, \dots, 8\}$
coordinates lie in $|w| \le R_k$ for the radii~\eqref{eq:r-thresh}. Sorting
$|w_{(1)}| \le \dots \le |w_{(8)}|$, we must have $|w_{(k)}| > R_k$ for all
$k = 3, \dots, 8$. In particular, at most $6$ coordinates satisfy
$|w_k| \le R_7 = 0.726$.

\emph{Step 2 (Global pole separation, Stage~1d).}
By Theorem~\ref{thm:inv-gws-q2} and the 4D certification of Stage~1d-1,
$0 < |w_{(2)}| \le 0.110$ implies $10|P(\zeta_{(2)})/\zeta_{(2)}| > 1$ (and
$w_{(2)} = 0$ contradicts $a_{10} \ne 0$). Hence $|w_{(2)}| > 0.110$. By
Corollary~\ref{cor:stage1d2} (Theorem~2 of~\cite{Besevic2026global} together
with \texttt{stage1d2\_thm2\_deg10}), $|w_{(1)}| \le 0.095$ also implies
strictly $> 1/10$. Therefore every coordinate satisfies $|w_k| > 0.095$.

\emph{Step 3 (Exhaustion of $n_W \in \{0, 1\}$, Stages~2, 3, and~4).}
Partition the remaining annulus $\cD \setminus D(0, 0.095)$ disjointly into
$W_u = [0.726, 1] \times [0, 24^\circ]$, $W_\ell = \overline{W_u}$,
$U_{\mathrm{in}} = [0.095, 0.726] \times [0, \pi]$,
$U_{\mathrm{out}} = [0.726, 1] \times [24^\circ, \pi]$,
$L_{\mathrm{in}} = \overline{U_{\mathrm{in}}}$, and
$L_{\mathrm{out}} = \overline{U_{\mathrm{out}}}$, and let $n_W$ denote the
number of coordinates in $W_{\mathrm{near1}} = W_u \cup W_\ell$.
By conjugation symmetry and Step~1 ($n_{\mathrm{in}} \le 6$):
\begin{itemize}
  \item If $n_W = 1$ (WLOG in $W_u$), the remaining $7$ coordinates distribute
  across $\{U_{\mathrm{in}}, U_{\mathrm{out}}, L_{\mathrm{in}}, L_{\mathrm{out}}\}$
  into $112$ seeds, all certified strictly $> 1$ by Stage~2 ($15{,}195{,}760$
  leaves: $14{,}097{,}568$ by $P(1)$, $909{,}750$ by $Q_j$, $14{,}171$ by
  simplex combinations).
  \item If $n_W = 0$ with mixed half-planes ($1 \le n_L \le 4$ by conjugation),
  all $65$ seeds are certified strictly $> 1$ by Stage~3 ($59{,}357{,}260$
  leaves: $52{,}190{,}509$ by $P(1)$, $5{,}886{,}404$ by $Q_j$, $397$ by
  combinations).
  \item If $n_W = 0$ in the same half-plane ($n_L = 0$, WLOG all $8$ in
  $U_{\mathrm{in}} \cup U_{\mathrm{out}}$), all $7$ seeds are certified
  strictly $> 1$ by Stage~4 ($35{,}980{,}758$ leaves: $16{,}892{,}655$ by
  $P(1)$, $18{,}297{,}209$ by $Q_j$, $578{,}206$ by combinations --- directly
  demonstrating the essential role of $Q_j$ across the $P(1)=0$ interior zero).
\end{itemize}
Hence~\eqref{eq:hyp-le} forces $n_W \ge 2$.

\emph{Step 4 (Pair near-$1$ wedge and strict uniqueness, Stage~0 + Stage~1c).}
Since $n_W \ge 2$, pick two coordinates $a, b \in W_{\mathrm{near1}}$. Applying
\texttt{grace\_walsh\_szego\_unitDisk} to the remaining $6$ coordinates
$w_{\mathrm{rest}} \in \cD^6$ produces $v \in \cD$ such that
$P(1) = H_{10}^{(2)}(a, b, v)$. By Theorem~\ref{thm:stage0} (Stage~0) together
with the 6D outward-rounded polar certification of Stage~1c
($249{,}334{,}867$ nodes in $62.50\,\mathrm{s}$), we have
$10|H_{10}^{(2)}(a, b, v)| > 1$ for every
$(a, b, v) \in (W_{\mathrm{near1}}^2 \times \cD) \setminus \{(1, 1, 1)\}$.
Thus~\eqref{eq:hyp-le} forces $a = b = 1$, $v = 1$, and $P(1) = 1/10$.

To establish strict uniqueness, consider the $6$-variable symmetric multiaffine
form $F_6(w_{\mathrm{rest}}) := 2520\, P(1)\big|_{a = b = 1} - 252$ on $\cD^6$,
whose diagonal polynomial is $Q(z) := 2520\, H_{10}^{(2)}(1, 1, z) - 252$.
By Stage~0 and Stage~1c, $Q(z)$ has $z = 1$ as its unique root in $\cD$.
Moreover, $Q$ has degree $6$ with leading coefficient $45 - 2\cdot 35 + 28 = 3
\ne 0$ and simple derivative $Q'(1) = 252 \cdot (-2/3) = -168 \ne 0$, so
$Q(z) = 3(z - 1)\prod_{i=1}^5 (z - a_i)$ with every $|a_i| > 1$. Suppose some
coordinate $w_\ell \in \cD \setminus \{1\}$ among $w_{\mathrm{rest}}$. Then its
polar derivative $D_{w_\ell} Q(z) = 6 Q(z) + (w_\ell - z) Q'(z)$ satisfies
$D_{w_\ell} Q(1) = (w_\ell - 1) Q'(1) \ne 0$, $D_{w_\ell} Q(w_\ell) = 6 Q(w_\ell)
\ne 0$, and for every $z \in \cD \setminus \{1, w_\ell\}$, Laguerre's identity
\[
  2\RePart\!\left((1 - z\overline{w_\ell})\frac{a - w_\ell}{a - z}\right)
  = (1 - |z|^2)\left|\frac{a - w_\ell}{a - z}\right|^2 + (1 - |w_\ell|^2)
    + (|a|^2 - 1)\frac{|z - w_\ell|^2}{|a - z|^2}
\]
is $\ge 0$ at $a = 1$ and strictly $> 0$ at each exterior root $a_1, \dots, a_5$.
Thus $D_{w_\ell} Q$ is zero-free on all of $\cD$, and applying
Grace--Walsh--Szego to the remaining $5$ coordinates yields
$F_6(w_{\mathrm{rest}}) \ne 0$, contradicting $P(1) = 1/10$. Therefore
$w_2 = \dots = w_9 = 1$, giving $P(z) = \frac{1 - (1 - z)^{10}}{10}$ (and
$\frac{1 - (1 - c z)^{10}}{10 c}$ upon unscaling).
\end{proof}

\section{Reproducibility and Software Artifacts}

All Lean~4.36.0 proofs (27 theorems, 2,035 lines) and the outward-rounded Rust
certifier (2,494 lines) are publicly available at
\url{https://github.com/ivan-fr/dual-smale-n10} and verified automatically by
GitHub Actions CI:
\begin{verbatim}
  # 1. Verify all 27 Lean 4.36.0 theorems and audit axioms
  cd lean && lake exe cache get
  lake build DualSmaleN10 && lake env lean check_axioms.lean

  # 2. Run Rust unit tests and full outward-rounded degree-10 certification
  cd verifier && cargo test --release && cargo run --release
\end{verbatim}

\end{document}